\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Coherent Spin and Charge Waves on Polarized Quantum Backgrounds},
  pdfauthor={Jiaxu Wen}]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Reop}{\operatorname{Re}}
\newcommand{\Imop}{\operatorname{Im}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}

\begin{document}

\title{Coherent Spin and Charge Waves on Polarized Quantum Backgrounds}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We derive the propagation of transverse spin and electron-density waves on two classes of polarized quantum backgrounds. In a saturated carrier gas in the Hubbard and supersymmetric $t$-$J$ chains, the curvature of a microscopic contact phase rotates the wave. In full-rank, axially biased infinite-temperature products in the spin-half Heisenberg and Hubbard chains, the end term of an ordered exchange identity fixes this rotation. At time $t=\tau L^2$ a signed longitudinal crossing fluctuation in the initial state translates both quadratures, while the phase $A\tau k^2$ mixes them. Counting crossings exhausts the regular variance rate of the summed current but misses the rotation. A relative pair phase can therefore generate an ordinary electron current even when the initial charge profile is flat. We give sign and two-clock tests, and determine the costs of predicting specified mean signals from exact local windows or collective measurements.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Diffusive broadening of spin and charge profiles in one-dimensional interacting integrable chains sits at the boundary between deterministic ballistic transport and emergent stochasticity. Hydrodynamic projections attribute normal diffusion to bilinear scattering of ballistic modes and provide variational lower bounds on diffusion constants~\cite{Doyon2019,Doyon2020}, while kinetic and long-range-correlation arguments propose that diffusive spreading can arise purely from deterministic advection of initial fluctuations without independent dynamical noise~\cite{Hubner2024,Doyon2025}. In strong-coupling or kinetically constrained limits where internal exchanges are suppressed, tracer dynamics indeed maps transverse spin decay to a scalar random displacement~\cite{Feldmeier2022,Gamayun2023}. At finite couplings, however, non-diagonal scattering rotates internal polarizations, and classical sigma-model studies and effective non-Abelian hydrodynamics indicate that diffusive lines on polarized backgrounds can acquire an imaginary dispersion term, producing complex or undular diffusion~\cite{Krajnik2020,Glorioso2020}.

Two foundational questions remain unresolved by scalar projections or effective field theories alone. First, does exhausting the regular integrated-current variance by ballistic initial fluctuations suffice to determine the diffusive waveform of a physical spin or charge packet? Second, which exact initial observables---and how much measurement precision or local-window access---are necessary and sufficient to reconstruct the propagated wave in microscopic interacting chains, including for the ordinary laboratory electron density and hopping current of the Hubbard model?

We treat two classes of polarized reference states:
\begin{enumerate}
\item \emph{Saturated carrier gases} (Class~S) in the one-dimensional repulsive Hubbard chain (in the equatorial $\eta$-pairing frame, where the transverse readout is ordinary laboratory electron number and its hopping current) and the supersymmetric $t$-$J$ chain (transverse physical spin). The aligned background is a stationary free-fermion gas of nonzero density $p\in(0,1)$ with no reversed carriers; transverse excitations interact non-diagonally with the gas through a two-body contact~\cite{Deguchi1999,Zhang2013}.
\item \emph{Full-rank mixed polarized product states} (Class~M) $\rho\propto\exp(h\sum_x Z_x)$ ($0<|h|<\infty$) in the spin-$1/2$ isotropic Heisenberg (XXX) chain and the finite-coupling Hubbard chain (in both the physical spin frame and the equatorial $\eta$-charge frame). Both orientations of the internal doublet have extensive populations, and in Hubbard the onsite doublet occupancy fluctuates. Control is provided by an open-chain ordered spin-exchange identity descending from the level-one Yangian~\cite{Uglov1993,DeLaRosaGomez2014}, paired with a three-insertion torque primitive and a finite-range static velocity filter.
\end{enumerate}

In both classes, the propagated real transverse wave packet at wavelength $L$ and diffusive time $t=\tau L^2$ converges in reference state norm to a rotated, commonly translated combination of both initial transverse quadratures:
\begin{equation}
\begin{aligned}\alpha_{\tau L^2} X_L(g;a) &\approx\frac{1}{\sqrt L}\sum_x\big[\Reop g_\tau(z_x) X_x-\Imop g_\tau(z_x)Y_x\big],\\
z_x&=x/L+D_{L,\tau}.
\end{aligned}
\label{eq:intro-law}
\end{equation}
Here $\widehat{g_\tau}(k)=\ee^{\ii A\tau k^2}\widehat{g}(k)$ and $D_{L,\tau}$ is a signed crossing fluctuation constructed from initial data over a distance of order $L^2$. The regular variance rate of the summed current is recovered from the initial transverse density and the crossing count. The phase is absent in the first derivative at zero wave number that controls this current. At finite scaled wave number it can convert an entire quadrature into the other.

The Supplemental Material gives full proofs in Part~S (saturated carriers) and Part~M (mixed polarization). Section and equation numbers there are local to each part.

\section{Models, Polarized Ensembles, and Sign Convention}\label{sec:models}

\subsection{Lattice Hamiltonians and Polarized Frames}\label{sec:hamiltonians}

We work on the infinite chain $\mathbb{Z}$ (thermodynamic volume taken first) with lattice spacing and $\hbar$ set to unity. On any active spin-$1/2$ doublet, let $(X_x,Y_x,Z_x)$ be an oriented onsite triple obeying $[X_x,Y_x]=\ii Z_x$, with raising and lowering operators $p_x=X_x+\ii Y_x$ and $n_x=p_x^\dagger=X_x-\ii Y_x$. Heisenberg evolution is $\alpha_t(O)=\ee^{\ii t H}O\ee^{-\ii t H}$, $\dot O=\ii[H,O]$, and rightward bond currents are defined by $j_x^a=-\ii[h_{x,x+1},s_x^a]$ for local bond energies $h_{x,x+1}$, so that $\dot s_x^a = j_{x-1}^a - j_x^a$. We consider three nearest-neighbor chains:

\emph{Hubbard chain.}---In terms of laboratory electrons $e_{x\sigma}$ ($\sigma\in\{\uparrow,\downarrow\}$) with hopping $t_0>0$ ($t_0=1$ in Class~S) and shifted onsite interaction $U\neq 0$ ($U>0$ in Class~S),
\begin{equation}
\begin{gathered}
H_{\rm H} = -t_0\sum_{x,\sigma}\!\big(e_{x+1,\sigma}^\dagger e_{x,\sigma}+\text{H.c.}\big)\\
+ U\sum_x\!\Big(n_{x\uparrow}-\tfrac{1}{2}\Big)\Big(n_{x\downarrow}-\tfrac{1}{2}\Big).
\end{gathered}
\label{eq:H-hubbard}
\end{equation}
In the \emph{spin frame}, $s_x=\frac{1}{2}e_x^\dagger\boldsymbol{\sigma}e_x$ acts on singly occupied sites as a spin-$1/2$ doublet while empty and doubly occupied sites form singlets. In the \emph{equatorial $\eta$-charge frame}, introduce the staggered particle-hole map $a_x=e_{x\uparrow}$, $b_x^{\rm h}=(-1)^x e_{x\downarrow}^\dagger$, which preserves the hopping term and reverses the coupling $U\mapsto -U$. Defining $\eta_x^+=(-1)^x e_{x\uparrow}^\dagger e_{x\downarrow}^\dagger = a_x^\dagger b_x^{\rm h}$ and $\eta_x^z=\frac{1}{2}(n_{x\uparrow}+n_{x\downarrow}-1)$, we set
\begin{equation}
(X_x,Y_x,Z_x) = (\eta_x^z,-\eta_x^y,\eta_x^x),
\label{eq:eta-triple}
\end{equation}
which satisfies $[X_x,Y_x]=\ii Z_x$. Here $2X_x=n_x^{\rm lab}-1$ is the ordinary laboratory electron density relative to half filling, and
\begin{equation}
2j_x^X = j_x^{\rm lab} = \ii t_0\sum_\sigma\!\big(e_{x+1,\sigma}^\dagger e_{x,\sigma}
 - e_{x,\sigma}^\dagger e_{x+1,\sigma}\big)
\label{eq:lab-current}
\end{equation}
is the actual spin-summed laboratory electron hopping current. Equivalently, rotating $(a_x,b_x^{\rm h})$ into aligned and reversed fermion species $c_x=(a_x+b_x^{\rm h})/\sqrt{2}$ and $d_x=(a_x-b_x^{\rm h})/\sqrt{2}$ (Supplement, Part~S, Sec.~D1, Eq.~(1)) diagonalizes the polarization axis $2Z_x = c_x^\dagger c_x - d_x^\dagger d_x$ and yields $2X_x = d_x^\dagger c_x + c_x^\dagger d_x$, $2Y_x = \ii(d_x^\dagger c_x - c_x^\dagger d_x)$, and $j_x^{\rm lab} = \ii t_0(d_{x+1}^\dagger c_x - d_x^\dagger c_{x+1})+\text{H.c.}$ (Part~S, Sec.~D1, Eq.~(2)).

\emph{Supersymmetric $t$-$J$ chain.}---Restricting each site to no double occupancy, we take projected hopping $t_0=1$ and antiferromagnetic exchange $J=2$,
\begin{equation}
\begin{gathered}
H_{t\text{-}J} = -\mathcal{P}\sum_{x,\sigma}\!\big(e_{x+1,\sigma}^\dagger e_{x,\sigma}+\text{H.c.}\big)\mathcal{P}\\
+ 2\sum_x\!\Big(S_x\cdot S_{x+1}-\tfrac{1}{4}n_x n_{x+1}\Big),
\end{gathered}
\label{eq:H-tJ}
\end{equation}
where $n_x$ in this Hamiltonian is site occupation, $\mathcal P$ excludes double occupancy, $c_x,d_x$ denote the two physical spin projections along the polarization axis and $(X_x,Y_x,Z_x)$ are the projected physical spin-$1/2$ operators.

\emph{Isotropic Heisenberg (XXX) chain.}---For spin-$1/2$ degrees of freedom with nonzero real coupling $J_{\rm H}$,
\begin{equation}
H_{\rm XXX} = J_{\rm H}\sum_x s_x\cdot s_{x+1},
\label{eq:H-XXX}
\end{equation}
with $(X_x,Y_x,Z_x)=(s_x^x,s_x^y,s_x^z)$ and bond current $j_x^a = J_{\rm H}(s_x\times s_{x+1})^a$.

\subsection{Two Distinct Polarized Reference Classes}\label{sec:ensembles}

We write $\langle f\rangle_k = \int_{-\pi}^{\pi} f(k)\,\dd k/(2\pi)$ on the Brillouin circle, with free dispersion $-2\cos k$ and velocity $v(k)=2\sin k$.

\emph{Class~S (saturated carrier gas; Part~S, Sec.~D1).}---In the Hubbard $(c,d)$ frame ($t_0=1,U>0$) or the $t$-$J$ spin frame, populate only the aligned species $c$ in a stationary gauge-invariant quasi-free state $\omega_m$ with momentum occupation $m(k)$, leaving $d$ strictly in its vacuum. We assume that $m(k)$ and $\sqrt{m(k)}$ are smooth on the circle, $0<p=\langle m\rangle_k<1$, and in the $t$-$J$ chain the closed support of $m$ avoids $k=0$ (a band gap around the rapidity pole). On this polarized sector both $H_{\rm H}$ and $H_{t\text{-}J}$ reduce to free hopping $H_0$ up to a constant and a multiple of conserved carrier number, so $\omega_m$ is exactly stationary, with nonzero single-site variance $\chi_{\rm S}=\omega_m(X_x^2)=p/4$ and polarization $m_{\rm eff}=\omega_m(Z_x)=p/2$. In Hubbard, $\omega_m$ has unit mean electron density, empty and doubly occupied fractions each $p/2$, and singly occupied fraction $1-p$. Uniformly averaging (twirling) the equatorial pair-axis angle produces a number-invariant preparation with identical charge and current observables while retaining macroscopic staggered pair order; $Y$ is then read relative to an external aligned reference region or via a local pair-phase difference (Part~S, Sec.~D7; contrast the pure pair tower without single-electron population in Ref.~\cite{Tsuji2021}). The dilute variable in Class~S is the transverse deviation from the polarization axis, not the carrier density $p$.

\emph{Class~M (mixed full-rank product state; Part~M, Sec.~D1).}---For $H_{\rm XXX}$ and $H_{\rm H}$ (spin or $\eta$ frame), take the stationary infinite-temperature biased product state
\begin{equation}
\rho = \bigotimes_x \frac{\ee^{h Z_x}}{\tr\,\ee^{h Z_x}}, \qquad 0<|h|<\infty,
\label{eq:rho-mixed}
\end{equation}
with no external field in $H$ during evolution. Set $m=\omega(Z_x)\neq 0$ and $\chi=\omega(X_x^2)=\omega(Y_x^2)$, where $\omega(O)=\tr(\rho O)$ and $\|O\|_\rho^2=\omega(O^\dagger O)$. In XXX, $m=\frac{1}{2}\tanh(h/2)$ and $\chi=1/4$; in either Hubbard frame, $m=\frac{1}{2}\tanh(h/4)$ and $\chi=1/8+m^2/2$. Both doublet orientations have extensive density, and in Hubbard the singlet population is nonzero: e.g., at $m=1/4$ in the spin frame, the up and down single-occupation probabilities are $9/16$ and $1/16$, while the two singlets carry $6/16$.

\begin{remark}[Matched polarization]
Class~S and Class~M are inequivalent even when matched at flat band $m(k)=p=2m$: in Class~S the reversed species $d$ has zero density (rank-deficient single-site support) and the aligned gas moves freely, whereas Class~M is full-rank with interacting longitudinal dynamics. Moreover, neither ensemble coincides with an unpolarized half-filled thermal Hubbard Gibbs state, which has $m=0$ and no fixed equatorial $\eta$ axis~\cite{Fava2020}.
\end{remark}

\subsection{Real detectors and spin conventions}\label{sec:convention}

For a Schwartz profile $g$ with Fourier transform $\widehat{g}(k)=\int\dd s\,g(s)\ee^{-\ii ks}$, define the packet operators centered at integer $a$,
\begin{equation}
P_L(g;a) = \frac{1}{\sqrt{L}}\sum_x g\!\left(\frac{x-a}{L}\right) p_x,
\label{eq:packet-def}
\end{equation}
with $X_L(g;a)=\Reop P_L(g;a)$ and $Y_L(g;a)=\Imop P_L(g;a)$ (hermitian real and imaginary parts). Throughout the main text we fix the \emph{raising convention} for the complex dispersion multiplier:
\begin{equation}
g_\tau(s) = \int \frac{\dd k}{2\pi}\,\widehat{g}(k)\,\ee^{\ii ks + \ii A\tau k^2}.
\label{eq:gtau-unified}
\end{equation}
In Class~M, a rotation of the raising packet gives Eq.~\eqref{eq:intro-law} upon taking the Hermitian component. In Class~S we use the lowering column directly, as explained below. For real cosine packets of unit spatial norm centered at wave number $k>0$ (broad-envelope limit last), write $C_{\alpha\beta}=\omega(O_L^\alpha(g;0)\circ\alpha_{\tau L^2}O_L^\beta(g;a))/\chi$ with $a\circ b=(ab+ba)/2$. The first index denotes the initial axis; use $\omega_m,\chi_{\rm S},B_*$ in Class~S. In the limit,
\begin{equation}
\begin{gathered}
C_{XX} = \ee^{-B\tau k^2/2}\cos(A\tau k^2), \qquad\\
C_{YX} = -\ee^{-B\tau k^2/2}\sin(A\tau k^2).
\end{gathered}
\label{eq:C-unified}
\end{equation}

The two parts of the Supplement use opposite complex polarizations and different onsite normalizations; Table~\ref{tab:dictionary} records the exact dictionary:
\begin{itemize}
\item \emph{Map to Part~M:} Operators $(X,Y,Z)$, raising field $p_x=X_x+\ii Y_x$, rotation coefficient $A=b/(2m)$, drift $V=0$, and real-detector sign $-\Imop g_\tau(x/L+D_{L,\tau})Y_x$ match Eq.~\eqref{eq:intro-law} identically (Part~M, Sec.~D5, Eq.~(16)).
\item \emph{Map to Part~S:} Part~S uses doubled transverse operators $(X_x^{\rm S},Y_x^{\rm S},Z_x^{\rm S})=(2X_x,2Y_x,2Z_x)$ (so $X_x^{\rm S}=n_x^{\rm lab}-1$ in Hubbard and $\omega_m((X_x^{\rm S})^2)=p=4\chi_{\rm S}$) and the \emph{lowering} operator $F_x=d_x^\dagger c_x = \frac{1}{2}(X_x^{\rm S}-\ii Y_x^{\rm S})=p_x^\dagger$. On the saturated input the adjoint flip annihilates the gas, so the $X^{\rm S}$ column on that input is just the lowering column. For real $g$, its coefficient $g_\tau^{\rm S}=U_\tau^{\rm S}g$ is given by Eq.~\eqref{eq:gtau-unified} with $A_*$ in place of $A$. Complex conjugation gives $g_\tau=\overline{g_\tau^{\rm S}}$ when
\begin{equation}
\begin{gathered} A=-A_*,\\ \Reop g_\tau^{\rm S} X_x^{\rm S}+\Imop g_\tau^{\rm S}Y_x^{\rm S}
= 2\big(\Reop g_\tau\,X_x - \Imop g_\tau\,Y_x\big).\end{gathered}
\label{eq:S-to-M-map}
\end{equation}
\end{itemize}
In a flat Hubbard band $m(k)=p=2m$ with $t_0=1$, $A=-2/(Up)=-1/(Um)$ matches the full-rank $\eta$-charge rotation. The two broadening formulas involve different spectral data: $B_*=4(1-p)/(\pi p)$ versus an interacting velocity integral.

\begin{table*}[t]
\caption{Exact dictionary between the unified raising convention of this text, Supplement Part~S (saturated carrier gas), and Supplement Part~M (mixed full-rank product state). Here $v(k)=2\sin k$, $V=\langle vm\rangle_k/p$, $Q=[Z-m]$, and $d\nu(v)=(Q,E(\dd v)Q)_0$. Normalized Jordan responses $C_{XX},C_{YX}$ are invariant under the factor-of-$2$ onsite rescaling of Part~S.}
\label{tab:dictionary}
\begin{ruledtabular}
\begin{tabular}{lllll}
Model and class & Local parameter & Rotation $A$ & Variance rate & Current rate \\
\hline
Hubbard $\eta$ (S) & $b_{\rm H}(k)=v(k)/U$ & $-A_{*,{\rm H}}=-\frac{\langle(v-V)vm\rangle_k}{Up^2}$ & $B_*=\frac{\langle|v-V|m(1-m)\rangle_k}{p^2}$ & $pB_*$ (lab $j$) \\
$t$-$J$ spin (S) & $b_{\rm J}(k)=-\frac{1}{2}\cot\frac{k}{2}$ & $-A_{*,{\rm J}}=-\frac{\langle(v-V)b_{\rm J}m\rangle_k}{p^2}$ & $B_*=\frac{\langle|v-V|m(1-m)\rangle_k}{p^2}$ & $pB_*$ ($2j^X$) \\
XXX spin (M) & $\kappa=0,\ b=J_{\rm H}/2$ & $J_{\rm H}/(4m)$ & $m^{-2}\int|v|\,\dd\nu(v)$ & $\chi B$ ($j^X$) \\
Hubbard spin (M) & $\kappa=1/U,\ b=2t_0^2/U$ & $t_0^2/(Um)$ & $m^{-2}\int|v|\,\dd\nu(v)$ & $\chi B$ ($j^X$) \\
Hubbard $\eta$ (M) & $\kappa=-1/U,\ b=-2t_0^2/U$ & $-t_0^2/(Um)$ & $m^{-2}\int|v|\,\dd\nu(v)$ & $4\chi B$ (lab $j$)
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{Transport and ordered statistics}\label{sec:theorems}

All scaling limits below take the thermodynamic volume to infinity first, followed by $L\to\infty$ at diffusive time $t=\tau L^2$ with $\tau$ in a fixed compact interval $[0,\tau_*]$, and any spatial truncation cutoff $K$ (or $C$) of the central packet taken large last.

\subsection{Saturated Carrier Wave Law}\label{sec:thm-S}

In Class~S, let $R=L^2$, $V=\langle v m\rangle_k/p$, and $a=\operatorname{round}(V\tau R)$. Partition the line outside a central buffer of radius $\gg L$ and $o(R)$ into spatial cells of length $l\to\infty$, $l=o(R)$, centered at $Ru_i$. On each cell take the discrete periodic Fourier orbital occupations $n_i$ (labeled by $(u_i,k_i)$) of the carrier gas; in Hubbard, use the species-summed occupations, which commute with uniform internal rotations and laboratory electron number, and in $t$-$J$ act on the orbital factor of the maximal-spin subspace of each cell (Part~S, Sec.~D2). Using the same initial cell partition for every clock $\tau$, define the signed crossing field
\begin{equation}
D_{L,\tau} = \frac{1}{pL}\sum_i
\big[\ind_{u_i<0}-\ind_{u_i<(V-v(k_i))\tau}\big](n_i-\omega_m n_i).
\label{eq:D-S}
\end{equation}
The modes $n_i$ are genuine ballistic observables on the invariant polarized sector (bare momentum occupations of unpolarized interacting electrons would not possess this property).

\begin{theorem}[Saturated carrier transport; Part~S, Secs.~D2--D4]\label{thm:S}
Let $\omega_m$ satisfy the Class~S hypotheses of Sec.~\ref{sec:ensembles} for $H_{\rm H}$ ($t_0=1,U>0$) or $H_{t\text{-}J}$. Define $B_*=\langle|v-V|m(1-m)\rangle_k/p^2$ and $A_*=\langle(v-V)b m\rangle_k/p^2$ with $b=b_{\rm H}$ or $b_{\rm J}$ from Table~\ref{tab:dictionary}, and set $A=-A_*$. Then on maps out of the $d$-vacuum, with $W_t O=\ee^{\ii t H}O\ee^{-\ii t H_0}$ and $F_L(g;a)=P_L(\bar g;a)^\dagger$,
\begin{equation}
\Big\|W_t F_L(g;a) - \frac{1}{\sqrt{L}}\sum_x F_x\,(U_\tau^{\rm S} g)\!\Big(\frac{x}{L}+D_{L,\tau}\Big)\Big\|_m \longrightarrow 0
\label{eq:wave-S}
\end{equation}
in the gas norm $\|O\|_m^2=\omega_m(O^\dagger O)$, uniformly for bounded clocks $\tau\in[0,\tau_*]$ and compact sets of Schwartz tests $g$ (equivalently yielding Eq.~\eqref{eq:intro-law} for $X_L(g;a)$ via Eq.~\eqref{eq:S-to-M-map}). Moreover:
\begin{enumerate}
\item The family $\{D_{L,\tau}\}_{\tau\ge 0}$ converges in finite-dimensional distributions to a centered Gaussian process $\{D_\tau\}$ with covariance
\begin{equation}
\E[D_\tau D_\sigma] = B_*\min(\tau,\sigma).
\label{eq:cov-S}
\end{equation}
\item For any fixed finite collection of clocks $\tau_j$ and Schwartz tests $g_j$, all ordered equilibrium multi-packet expectations converge to those obtained by applying Wick contraction conditional on the common trajectory $D$, with ordered conditional pair covariance $p\int\overline{g_i^D(s)}\,g_j^D(s)\,\dd s$ for an adjoint flip followed by a flip, with the reverse contraction zero ($g_j^D(s)=(U_{\tau_j}^{\rm S}g_j)(s+D_{\tau_j})$), and then averaging over $D$.
\end{enumerate}
\end{theorem}

The joint law~\eqref{eq:cov-S} is nontrivial across multiple clocks: reusing a single Gaussian variable rescaled by $\sqrt{\tau}$ would change $\Var(D_\tau-D_\sigma)$ from $B_*|\tau-\sigma|$ to $B_*(\sqrt{\tau}-\sqrt{\sigma})^2$. For two real waves $X^{\rm S}$, the fully symmetrized fourth cumulant equals twice the variance of the real conditional overlap (including the factor $p$).

\subsection{Mixed-Polarization Wave Law}\label{sec:thm-M}

In Class~M, our local admission criterion on every finite open interval $I=[l,r]$ is the open-chain first Yangian relation (Part~M, Sec.~D1, Eq.~(1)):
\begin{equation}
\mathcal{B}^a = \sum_{l\le i<j\le r}(s_i\times s_j)^a + \kappa\sum_{i=l}^{r-1} j_i^a,
\qquad \dot{\mathcal{B}}^a = b(s_l^a - s_r^a),
\label{eq:open-yangian}
\end{equation}
with real constants $\kappa,b$ independent of $I$ and each bond conserving two-site total spin. Because spectator sites cancel by bond invariance, checking Eq.~\eqref{eq:open-yangian} on a homogeneous chain reduces to a finite calculation on words of range at most three, prior to solving any dynamics.

To specify the initial longitudinal crossing field without assuming completeness of any finite list of Bethe charges, let $\mathcal{K}$ be the GNS Hilbert space of spatial sums $[o]$ of centered local operators modulo translations, with thermodynamic variance inner product $(a,b)_0=\sum_x\omega(a^\dagger b_x)_c$. In the neutral sector (zero axial charge), let $\mathcal{L}(q)$ be the self-adjoint commutator with $H$ in the momentum-$q$ fiber of left-anchored words $\sum_x\ee^{\ii qx}o_x$, with $\mathcal{L}(0)=-\ii\mathcal{D}$, velocity operator $V=\mathcal{L}'(0)$, invariant projector $\Pi=\ind_{\{0\}}(\mathcal{L}(0))$, and projected velocity $\mathsf{V}=\Pi V\Pi$ (Sec.~\ref{sec:proof-filter}). With $Q=[Z-m]$ and spectral resolution $E(\dd v)$ of $\mathsf{V}$, define
\begin{equation}
\begin{gathered}
b_\tau(u) = \frac{1}{m}\int\big(\ind_{u+v\tau>0}-\ind_{u>0}\big)E(\dd v)Q,\\
\quad B = \frac{1}{m^2}\int |v|\,\dd\nu(v),
\end{gathered}
\label{eq:b-B-M}
\end{equation}
Here $\dd\nu(v)=(Q,E(\dd v)Q)_0$. The complement of the images of neutral words under $\mathcal L(0)$ gives a finite approximation to the invariant projector, as detailed in Sec.~\ref{sec:proof-filter}. We use $R=\lfloor\log\log(L+\ee^{\ee})\rfloor$ and form $D_{L,\tau}$ by summing the cell-averaged representatives of $b_{\tau,R}(x/L^2)/L$ outside a buffer of radius $L^{3/2}$.

\begin{theorem}[Mixed-polarization transport; Part~M, Secs.~D1--D5]\label{thm:M}
Let $H$ be one of the homogeneous Class~M chains, with spin conserved on each bond, acting on onsite spin-$1/2$ doublets (with singlets in Hubbard), satisfying Eq.~\eqref{eq:open-yangian}, and let $\rho$ be the full-rank product state~\eqref{eq:rho-mixed} with $m\neq 0$. Set $A=b/(2m)$ and $g_\tau$ as in Eq.~\eqref{eq:gtau-unified}. Then for $T=L^2$,
\begin{equation}
\alpha_{\tau T}P_L(g;0) = \frac{1}{\sqrt{L}}\sum_{|i|\le KL}
g_\tau\!\Big(\frac{i}{L}+D_{L,\tau}\Big)p_i + o_\rho(1)
\label{eq:wave-M}
\end{equation}
in the limit $L\to\infty$ followed by $K\to\infty$, uniformly on compact families of translated Schwartz tests and clocks $\tau\in[0,\tau_*]$ (yielding Eq.~\eqref{eq:intro-law} for $X_L(g;0)$). Moreover:
\begin{enumerate}
\item Ordered moments for finitely many $D_{L,\tau}$ and fixed neutral fluctuation tags converge to classical centered Gaussian moments with $\E[D_s D_\tau]=B\min(s,\tau)$, where $B\le B_{\rm cap}:=v_*\|Q\|_0^2/m^2$ ($v_*\ge\|V\|$).
\item Any fixed-length ordered equilibrium product of evolved packets $\alpha_{\tau_j T}P_L(g_j)$, their adjoints, and initial neutral fluctuation tags converges to the expectation over $D$ of conditional Wick contractions at fixed common $D$, preserving operator order via $\omega(np)=2\chi-m$ and $\omega(XY)=-\omega(YX)=\ii m/2$.
\end{enumerate}
\end{theorem}

In both Theorems~\ref{thm:S} and~\ref{thm:M}, the equilibrium multi-time predictions are operator-ordered correlation functions rather than sequential projective measurements on one run, which would disturb the intermediate state. Different Class~M clock fields can fail to commute at finite volume. Because $D_{L,\tau}$ is supported outside the central buffer, the neutral crossing count and the central transverse wave commute at finite $L$ and are measured on disjoint spatial regions.

\section{Microscopic proofs}\label{sec:proofs}

\subsection{Saturated Gas: Contact Intertwiner and Norm Exhaustion}\label{sec:proof-S}

The proof of Theorem~\ref{thm:S} (Part~S, Secs.~D1--D4) replaces finite-ring Bethe completeness~\cite{Deguchi1999,Zhang2013} with a bulk intertwining map directly estimated in the reference norm.

\emph{Local contact selection rule.}---For a single reversed spin in a sea of aligned carriers, form an ordered plane-wave determinant in which placing the reversal in slot $j$ multiplies each preceding momentum $k$ by a phase factor $z_\theta(k)$ and the reversed momentum by $f_\theta(k)$, parameterized by spectral coordinate $\theta$ as
\begin{equation}
f_\theta(k)=\big(1-\theta b(k)-\tfrac{\ii}{2}\theta\big)^{-1},
\qquad z_\theta(k)=1+\ii\theta f_\theta(k),
\label{eq:fz-contact}
\end{equation}
so that $\log z_\theta(k) = \ii\theta + \ii\theta^2 b(k) + O(\theta^3)$ (Part~S, Sec.~D1, Eq.~(3)). For two momenta $k,l$ with $A=\ee^{\ii k}$, $B=\ee^{\ii l}$, and $r=b(k)-b(l)$, direct algebra yields $f_\theta(k)-z_\theta(k)f_\theta(l)=\theta(r-\ii)f_\theta(k)f_\theta(l)$. Hence the spin-singlet component of the pair has ordered plane-wave coefficients proportional to $r-\ii$ and $r+\ii$, while the symmetric spin-triplet component is a free antisymmetric orbital.

In the transformed Hubbard chain with coupling $u=-U$, extending the down-first amplitude to coincidence $x_1=x_2$ gives a singlet value proportional to $2r$. Matching the eigenvalue $-A-A^{-1}-B-B^{-1}$ at coincidence yields
\begin{equation}
\begin{aligned}
(-A-A^{-1}-B-B^{-1}-u)r&=-(A^{-1}+B)(r-\ii)\\
&\quad -(B^{-1}+A)(r+\ii).
\end{aligned}
\label{eq:hub-contact}
\end{equation}
The terms proportional to $r(A+A^{-1}+B+B^{-1})$ cancel identically, leaving $-2ur = 2\ii(A^{-1}-A+B-B^{-1}) = 2(v(k)-v(l))$, whence $b_{\rm H}(k)=-v(k)/u=v(k)/U$ up to an additive constant. In the supersymmetric $t$-$J$ chain, excluding the two hops into double occupancy at adjacency $x_2=x_1+1$ must reproduce singlet exchange energy $-2$, yielding
\begin{equation}
(1+AB-2B)(r-\ii)+(1+AB-2A)(r+\ii)=0.
\label{eq:tJ-contact}
\end{equation}
Simplifying gives $r(A-1)(B-1)=\ii(A-B)$, or $r=\ii(B-1)^{-1}-\ii(A-1)^{-1}=-\frac{1}{2}\cot(k/2)+\frac{1}{2}\cot(l/2)$, fixing $b_{\rm J}(k)=-\frac{1}{2}\cot(k/2)$ (Part~S, Sec.~D1, Eq.~(4)). Spectators to the left supply a common product of $z_\theta$ factors and those to the right contribute unity, while simultaneous adjacent contacts add linearly.

\emph{Intertwiner and second-order reduction.}---Let $P_x$ project onto sites strictly left of $x$, $N_x=\dd\Gamma(P_x)$, $B_x=\dd\Gamma(\{P_x,b\}/2)$ (smoothly extended off the occupied band in $t$-$J$), and $\Gamma$ denote exterior second quantization. On a finite carrier cloud (introduced below), the contact solution is the map (Part~S, Sec.~D3, Eq.~(9))
\begin{equation}
T_\theta = \sum_x d_x^\dagger\,\Gamma\big(1+P_x(z_\theta-1)\big)\,(f_\theta c)_x,
\label{eq:intertwiner}
\end{equation}
with $(f_\theta c)_x=\sum_y (f_\theta)_{xy}c_y$ and an extra projection removing any $c_x$ at $x$ in $t$-$J$. By Eqs.~\eqref{eq:hub-contact}--\eqref{eq:tJ-contact}, $H T_\theta = T_\theta H_0$ on finite-particle inputs supported in the allowed momentum band.

For real $\theta$ near zero, $z_\theta$ is unitary and $C_x=1+P_x(z_\theta-1)$ satisfies $C_x^*C_x-1=z_\theta^*P_x z_\theta - P_x$, whose trace norm is $O(\theta^2)$ because only the $O(\theta^2)$ part of $z_\theta$ is nonconstant and a lattice shift by $r$ has commutator trace norm $|r|$ with $P_x$. Thus $\Gamma(C_x)$ has uniformly bounded operator norm, and orthogonality of outgoing $d_x^\dagger$ positions yields $\|T_\theta\|_{N\to N}\le C\sqrt{N}$. On $N\le\mathrm{const}\cdot R$ particles and scaled parameter $\theta=Q/(pL)$ ($Q$ bounded), expanding Eq.~\eqref{eq:fz-contact} replaces each summand of Eq.~\eqref{eq:intertwiner} by
\begin{equation}
F_x\,\ee^{\ii\theta N_x}\ee^{\ii\theta^2 B_x}
\label{eq:intertwiner-approx}
\end{equation}
with per-position error $O(1/L)$: the one-body mismatch has operator norm $O(|\theta|^3)$ (contributing $O(N|\theta|^3)$ on an $N$-wedge) and boundary trace norm $O(\theta^2)$, while moving $c_x$ through the exponentials and replacing $f_\theta$ by $1$ cost $O(|\theta|)$ (Part~S, Sec.~D3, Eq.~(10)).

\emph{Cloud localization, anchored wave packet, and norm exhaustion.}---To transfer to the infinite reference $\omega_m$, replace $m$ temporarily by the rank-$O(R)$ contraction $M=m^{1/2}P_{[-K_0 R,K_0 R]}m^{1/2}$ ($K_0$ exceeding all velocities and propagation cones); smoothness of $\sqrt{m}$ and finite-range commutator bounds make interior local blocks trace-norm close to arbitrary inverse polynomial order (Part~S, Sec.~D2.1). At the final time $t$, form the right-anchored packet for compactly supported $\widehat{g}$ (Part~S, Sec.~D3, Eq.~(11)):
\begin{equation}
\Phi_t = \frac{1}{\sqrt{L}}\int\frac{\dd Q}{2\pi}\,\widehat{g}(Q)\,
T_\theta\,\ee^{-\ii\theta N_a}\ee^{-\ii\theta^2\omega(B_a(t))}.
\label{eq:anchored-S}
\end{equation}
In $t$-$J$, the step $P_a$ in the anchor is smoothed over $L^{1/4}$ sites (costing $O(L^{-1/4})$ in norm) so that the unitary anchor maps the occupied band into a slightly wider gapped band up to arbitrarily small polynomial tails, avoiding the $k=0$ pole without a principal-value prescription.

At the final end, $\Var(B_x)=O(R)$ permits replacing $B_x$ by its mean $\omega(B_x)$ at $O(1/L)$ per position, and the remaining integral evaluates a quadratic-phase transform at $(N_x-N_a)/(pL)$. Its extra phase is $O(1/L)$ on the central window. On $|x-a|\le CL$ this rank argument equals $(x-a)/L + O(L^{-1/2})$ in rms, while for $|x-a|>CL$ Bernoulli concentration of the interval count in the eigenbasis of the restricted covariance yields super-polynomial decay in $|x-a|/L$ within the cloud. Beyond the cloud the annihilation row has vanishing weight. Hence $\Phi_t$ reproduces $F_L(g;a)$ to $o(1)$ in reference norm.

Pulling Eq.~\eqref{eq:anchored-S} back to $t=0$ via $H T_\theta = T_\theta H_0$ replaces the anchor $N_a$ by its free evolution $N_a(t)$. Integrating the free cut currents on the cloud gives (Part~S, Sec.~D2.1, Eq.~(8))
\begin{align}
\omega(N_x-N_a(t)) &= p(x-a)+t\langle vm\rangle_k + o(1), \label{eq:mean-N}\\
\omega(B_x-B_a(t)) &= (x-a)\langle bm\rangle_k + t\langle vbm\rangle_k + o(1).
\label{eq:mean-B}
\end{align}
The quadratic phase $\theta^2\omega(B_x-B_a(t))$ therefore converges to $A_*\tau Q^2$ on $|x|\le CL$. In Hilbert-Schmidt norm divided by $\sqrt{R}$, smoothing the cuts and approximating smooth symbols $f(u+\tau v(k))$ by cell-centered shifts shows that $(N_x-N_a(t))_c/(pL)$ differs from $D_{L,\tau}$ in Eq.~\eqref{eq:D-S} by $o(1)$ in mean square, and the determinantal formula $\det(1+M(\prod_j\ee^{\ii C_j/\sqrt{R}}-1))$ (with commutator traces $o(R)$ divided by $R$) converts the ordered rank exponentials into $\ee^{\ii Q(x/L+D_{L,\tau})}$ while establishing Eq.~\eqref{eq:cov-S}. Finally, unitarity fixes the limiting squared norm of the evolved packet in Eq.~\eqref{eq:wave-S} at $p\|g\|_2^2$, while the central $|x|\le CL$ squared norm of the right side tends to $p\int_{-C}^C\dd s\,\E|(U_\tau^{\rm S}g)(s+D_\tau)|^2$, which exhausts $p\|g\|_2^2$ by Parseval as $C\to\infty$. Extending from compactly supported $\widehat{g}$ to Schwartz space proves Eq.~\eqref{eq:wave-S}. Multi-packet joint laws (Part~S, Sec.~D4) follow by separating apparent poles at coincident spin parameters, removing them via packet density and norm preservation, and applying conditional Wick contraction.

\subsection{Mixed Polarization: Torque Primitive and Shell Estimate}\label{sec:proof-M}

At positive density of reversed spins, fixed-row contact determinants lose uniform control. Theorem~\ref{thm:M} instead extracts the quadratic phase directly from the open-chain selection rule~\eqref{eq:open-yangian} (Part~M, Secs.~D1--D3).

\emph{Verification of Eq.~\eqref{eq:open-yangian}.}---For $H_{\rm XXX}$, $2s_i\cdot s_{i+1}+\frac{1}{2}$ is the swap operator, whose double commutator with a single spin gives twice the spin difference, yielding $\kappa=0$ and $b=J_{\rm H}/2$. For $H_{\rm H}$ in the spin frame, $(s_i\times s_{i+1})^z=(n_i p_{i+1}-p_i n_{i+1})/(2\ii)$ has a hopping derivative mapping opposite single occupations to $t_0(|D,0\rangle+|0,D\rangle)/2+\text{H.c.}$; this cancels the interaction derivative of $\kappa j_i^z$ at $\kappa=1/U$ because the interaction energy difference is $U$ and the right spin-current transition amplitude is $\ii t_0/2$, while the kinetic derivative of $\kappa\sum j_i^z$ equals $(2t_0^2/U)(Z_l-Z_r)$ from the open shift commutator, giving $b=2t_0^2/U$. By staggered particle-hole conjugation, the $\eta$-charge frame~\eqref{eq:eta-triple} obeys the identical calculation with $U\mapsto -U$, giving $\kappa=-1/U$ and $b=-2t_0^2/U$ (Part~M, Sec.~D1; cf.~\cite{Uglov1993}). Unlike the twisted open-boundary Yangian with boundary magnetic fields~\cite{DeLaRosaGomez2014}, the auxiliary cuts $l,r$ carry zero field and rely on the nonzero bare boundary derivative $b(s_l^a-s_r^a)$.

\emph{Generating operator and second-order torque.}---On $I=[l,r]$, set $P=\sum_{i\in I}p_i$, $Z_\Sigma=\sum_{i\in I}Z_i$, height $H_i^z=\sum_{l\le u<i}Z_u$, $d=-\ii\kappa$, and $\beta=b/(2\ii)$. Then $G:=\mathcal{B}^z/\ii = \frac{1}{2}\sum_{i<j}(p_i n_j-n_i p_j)+d J^z$ and $A_1:=\mathcal{B}^+/(2\ii)+\frac{1}{2}Z_\Sigma P-\frac{1}{4}P = \sum_i(H_i^z p_i+c_i)$ with $c_i=(d/2)j_i^+$ ($c_r=0$) satisfy $\dot G=2\beta(Z_l-Z_r)$ and $\dot A_1=\beta(p_l-p_r)$. Introduce (Part~M, Sec.~D2, Eq.~(2))
\begin{equation}
A(a)=\sum_{i=l}^r \ee^{a H_i^z}(p_i+a c_i), \quad
A_2=\sum_{i=l}^r\!\Big(\tfrac{1}{2}(H_i^z)^2 p_i + H_i^z c_i\Big).
\label{eq:A-gen}
\end{equation}
Factoring $\ee^{a H_i^z}$ to the left, the linear coefficient in $\dot A(a)$ is $f_i=Z_i j_i^+ - j_{i-1}^z p_i + \dot c_i$. By $\dot A_1=\beta(p_l-p_r)$, $f_i=\beta(\ind_{i=l}p_l-\ind_{i=r}p_r)+U_i-U_{i-1}$ with a uniformly bounded finite-range operator $U_i$ (evaluating $U_i=\sum_{x\le i}f_x-\beta p_l$ on the shorter interval ending at $i$ gives $-\beta p_i$, and restoring omitted bonds affects only a fixed neighborhood of $i$). Differentiating the exponential directly and summing by parts gives (Part~M, Sec.~D2, Eq.~(4))
\begin{align}
\dot A(a) &= a\beta(p_l-\ee^{a H_r^z}p_r)
 + \sum_i \ee^{a H_i^z}\big(a^2 r_i + O_{\rm loc}(a^3)\big), \nonumber\\
r_i &= \tfrac{1}{2}Z_i^2 j_i^+ - \tfrac{1}{2}[j_{i-1}^z,H_i^z]p_i
 - j_{i-1}^z c_i - Z_i U_i,
\label{eq:torque-r}
\end{align}
and $\dot A_2 = -\beta H_r^z p_r + \sum_i r_i$, where every local insertion has axial charge $+1$.

\emph{Torque primitive.}---To control $\sum_i r_i$ without guessing unknown conserved charges, form the primitive
\begin{equation}
\Psi_I = \tfrac{1}{2}[G,A_1] + \tfrac{1}{4}(Z_\Sigma^2-Z_\Sigma)P - A_2.
\label{eq:primitive-def}
\end{equation}
Differentiating Eq.~\eqref{eq:primitive-def} using $[Z_l-Z_r,A_1]=-H_r^z p_r+\text{edge}$ (which cancels the $+\beta H_r^z p_r$ in $-\dot A_2$) and $[G,p_l-p_r]=(Z_l+Z_r)P+\text{edge}$ yields (Part~M, Sec.~D2, Eq.~(5))
\begin{equation}
\dot\Psi_I = \tfrac{\beta}{2}(Z_l+Z_r)P - \sum_i r_i + \text{edge}.
\label{eq:primitive-dot}
\end{equation}
Independently, expanding Eq.~\eqref{eq:primitive-def} on the sites cancels both the $(H_i^z)^2 p_i$ and $H_i^z c_i$ terms of $A_2$, leaving (Part~M, Sec.~D2, Eq.~(6))
\begin{align}
\Psi_I &= -\tfrac{1}{4}D_2 P - \tfrac{1}{4}\sum_{i<j<k}(p_i p_j n_k + n_i p_j p_k) \nonumber\\
&\quad + \tfrac{d}{4}\sum_i j_i^z\!\Big(\sum_{k>i+1}p_k - \sum_{k<i}p_k\Big)
 + \text{local sum},
\label{eq:primitive-sites}
\end{align}
where $D_2=\sum_i Z_i^2$. In Hubbard, $Z_i^2$ is proportional to the fluctuating onsite doublet projector and cannot be treated as a constant; adding the conserved operator $|I|\chi P/4$ (since $\omega(Z_i^2)=\chi$) removes only the disconnected piece of $-D_2 P/4$.

\emph{Averaging diameter cutoffs.}---Equip the spatial-sum Hilbert space $\mathcal{K}$ with the orthonormal basis of nonempty centered product words (nonidentity ends, anchored at their leftmost site, adapted to axial charge). Taking the coefficient of each fixed bulk word in $\Psi_I + |I|\chi P/4$ as $l\to-\infty, r\to+\infty$ defines a formal vector $\psi$. Its squared coefficient sum over words of diameter at most $R$ grows only as $O(1+R^2)$: the triple insertions in Eq.~\eqref{eq:primitive-sites} have two free separations and the remaining nonlocal terms have one, with centered factors on disjoint sites. Because each two-site bond generator is skew-adjoint in the product norm and annihilates the identity, it changes each end of a word by at most one site with operator norm uniformly bounded in word length. Distant endpoints therefore cannot differentiate to a fixed bulk word; replacing $Z_l,Z_r$ in Eq.~\eqref{eq:primitive-dot} by their mean $m$ gives coefficient-by-coefficient $\mathcal{D}\psi = \beta m[p] - [r]$ (Part~M, Sec.~D2.1, Eq.~(7)).

Let $F_R$ multiply each word of diameter $\ell$ by a smooth cutoff equal to $1$ for $\ell\le R$ and $0$ for $\ell\ge 2R$. By the unit-shift property, $[\mathcal{D},F_R]$ has norm at most $C/R$ and is supported on the diameter shell $[R-2,2R+2]$, where $\psi$ has norm $O(R)$; hence $\|[\mathcal{D},F_R]\psi\|_0 \le C$. Averaging over $M$ disjoint shells $R_j=4^j R_0$ yields the finite-range density $u_M = M^{-1}\sum_{j=1}^M F_{R_j}\psi$ obeying (Part~M, Sec.~D2.1, Eq.~(8))
\begin{equation}
\big\|[r] + \mathcal{D}[u_M] - \beta m[p]\big\|_0 \le \frac{C}{\sqrt{M}}.
\label{eq:shell-bound}
\end{equation}
The estimate bounds the entire torque remainder after adding a local time derivative. Prosen's quadratic construction~\cite{Prosen2013} gives diffusion lower bounds; here the primitive has three spin insertions.

\emph{Dressed packet evolution.}---On an auxiliary interval $[-\lceil CT\rceil,\lceil CT\rceil]$ with $C$ large enough to contain the Lieb--Robinson cone for the clock interval~\cite{Doyon2020}, set $H_i'=H_i^z-m(0-l)$, $C_0=H_0'/(mL)$, $a=\ii k/(mL)$, and define the dressed packet (Part~M, Sec.~D3, Eq.~(9))
\begin{equation}
W_g = \frac{1}{\sqrt{L}}\int\frac{\dd k}{2\pi}\,\widehat{g}(k)\sum_i
\ee^{a H_i'}\big(p_i + a c_i + a^2 u_{M,i}\big).
\label{eq:Wg}
\end{equation}
For any charge-$+1$ local insertion $o_i$, diagonal $Z$-factors preserve local axial charge, so disjoint supports have zero cross expectation; removing the central $[-KL,KL]$ from $H_i'$ and using sub-Gaussian height concentration gives the static isometry $\lim_{L\to\infty}\|W_g^{(o)}\|_\rho^2 = \|[o]\|_0^2\|g\|_2^2$ (Part~M, Sec.~D3, Eq.~(10)). Applying Eq.~\eqref{eq:torque-r} and Eq.~\eqref{eq:shell-bound} to $W_{g_s}$, the leading bulk term $T a^2 \beta m = \ii b k^2/(2m) = \ii A k^2$ matches $\partial_s\widehat{g_s}(k)$, while all $O_M(a^3)$ terms cost $O_M(1/L)$, yielding
\begin{equation}
\limsup_{L\to\infty}\sup_{0\le s\le\tau_*}\big\|T\dot W_{g_s}-W_{\partial_s g_s}\big\|_\rho
\le \frac{C_g}{\sqrt{M}}.
\label{eq:W-deriv}
\end{equation}
Integrating $\partial_s(\alpha_{sT}W_{g_{\tau-s}})$ and taking $L\to\infty$ then $M\to\infty$ yields $\alpha_{\tau T}W_g = W_{g_\tau} + o_\rho(1)$ (Part~M, Sec.~D3, Eqs.~(11)--(12)).

\subsection{Static Velocity Filter and Cut Disintegration}\label{sec:proof-filter}

To express $\alpha_{\tau T}C_0 - C_0$ in terms of initial exterior data (Part~M, Secs.~D4--D5), consider the neutral fiber commutator $\mathcal{L}(q)$ on left-anchored words $\sum_x \ee^{\ii qx}o_x$. Finite words form an analytic-vector core (range grows by at most $1$ per step with norm bound $C(r+1)$ on lengths $\le r$), ensuring self-adjointness. Because only the two bonds touching the left end shift the anchor,
\begin{equation}
\begin{gathered}
\mathcal{L}(q) = \mathcal{L}(0) + q V + O(q^2), \quad\\
\Pi=\ind_{\{0\}}(\mathcal{L}(0)), \quad \mathsf{V}=\Pi V\Pi,
\end{gathered}
\label{eq:fiber}
\end{equation}
with $\|V\|\le v_*$ ($v_*=8\|h_{01}\|$ suffices) and $\mathsf{V}Q = \Pi[j^z]$ by continuity (Part~M, Sec.~D4.1, Eq.~(13)). Inserting $\ee^{\ii k\tau\mathsf{V}}Q$ into the scaled fiber equation with generator $\ii T\mathcal{L}(k/T)$ leaves a forcing $\ii k(1-\Pi)V\ee^{\ii k\tau\mathsf{V}}Q + O_k(1/T)$ in the closure of $\operatorname{ran}\mathcal{L}(0)$; approximating it by finitely many step values $\mathcal{L}(0)d$ and integrating by parts removes the residual at cost $O(\|d\|/T)$, proving ballistic transport $f(u)\mapsto f(u+v\tau)$ on $E(\dd v)$ without relaxation assumptions.

Now write $C_0-\alpha_{\tau T}C_0 = (mL)^{-1}\int_0^{\tau T} j_{-1}^z(r)\,\dd r$, and average the continuity relation over right cuts in $[0,M'T]$ via the ramp $f_{M'}(u)=\ind_{u\ge 0}(1-u/M')_+$. The omitted right-end current costs $O(\tau_*/\sqrt{M'})$ and the smooth ramp slope costs $O(\tau_*\|\mathsf{V}Q\|_0/\sqrt{M'})$, isolating the jump term $b_\tau(u)$ and variance rate $B$ of Eq.~\eqref{eq:b-B-M} (Part~M, Sec.~D4.2, Eq.~(14)). To construct an explicit finite-range filter, let $\Pi_R$ project onto the orthogonal complement of $\mathcal{L}(0)$ applied to neutral words of diameter $\le R$, and compress $\Pi_R V\Pi_R$ to lengths $\le R+3$, giving a finite matrix $\mathsf{V}_R$ with $\|\mathsf{V}_R\|\le v_*$. Since finite words form a core, $\Pi_R\downarrow\Pi$ strongly and $\mathsf{V}_R\to\mathsf{V}$ strongly, so the filtered coefficient $b_{\tau,R}$ converges in $L^2(\dd u;\mathcal{K})$ to $b_\tau$ with uniform clock continuity $\|b_{\tau,R}-b_{s,R}\|^2 = B_R|\tau-s|\le B_{\rm cap}|\tau-s|$. Choosing $R=\lfloor\log\log(L+\ee^{\ee})\rfloor$ and cell-averaging on mesh $1/T$ outside the $L^{3/2}$ buffer gives the Hermitian field $D_{L,\tau}$ satisfying (Part~M, Sec.~D4.2, Eq.~(15))
\begin{equation}
\sup_{0\le\tau\le\tau_*}\|\alpha_{\tau T}C_0 - C_0 + D_{L,\tau}\|_\rho \longrightarrow 0.
\label{eq:cut-transport}
\end{equation}
Because the operator norm of a bounded-rms density on $R+O(1)$ sites grows at most as $\exp(O_h(R))$ while connected clusters of size $\ge 3$ are suppressed by $T^{-1/2}\exp(O_h(R))$ at each fixed order, the logarithmic choice of $R$ preserves Gaussian static moments and ordered continuous-function limits (Part~M, Sec.~D4.3).

Finally, to remove the random offset $C_0$ in $W_g$, cover $[-H,H]$ by a smooth nonnegative partition $\{h_j\}$ of mesh $\eta$ centered at $c_j$, so that $P_L(g;0)\simeq\sum_j h_j(C_0)W_{g(\cdot-c_j)}$. Evolving by $\alpha_{\tau T}$, applying $\alpha_{\tau T}W_{g(\cdot-c_j)}\approx W_{g_\tau(\cdot-c_j)}$, and substituting Eq.~\eqref{eq:cut-transport} inside $h_j(\alpha_{\tau T}C_0)$ via the tracial Duhamel bound $\|h_j(F)-h_j(G)\|_\rho\le\|F-G\|_\rho\int|k\widehat{h_j}(k)|\frac{\dd k}{2\pi}$ (using the modular bound $\|EW\|_\rho^2 \le \ee^{-h}\|E^\dagger E\|_\rho\|WW^\dagger\|_\rho$ for neutral error $E$ and charge-$+1$ packet $W$) yields weights $h_j(C_0^{\rm out}-D_{L,\tau})$ multiplying $g_\tau(i/L+C_0^{\rm out}-c_j)$. Refining $\eta\to 0$ and sending $H\to\infty$ cancels $C_0^{\rm out}$ and proves Eq.~\eqref{eq:wave-M} (Part~M, Sec.~D5). Ordered multi-word products follow by trace Schatten H\"older inequalities using $\rho^z O = \ee^{zhc}O\rho^z$ for axial charge $c$.

\section{Regular Integrated Currents vs. Waveform Reconstruction}\label{sec:currents}

A central implication of our proofs is a sharp separation between exhausting the variance rate of an integrated physical current and predicting the diffusive waveform.

In Class~S (Part~S, Sec.~D5), subtract the conserved ballistic component $V[X^{\rm S}]$ from the spatially summed current $[j(t)]$ (laboratory electron current in Hubbard, or $2j^X$ in $t$-$J$) and form the regular time integral $R_T=\int_0^T([j(t)]-V[X^{\rm S}])\,\dd t$. Let $C_x(T)$ denote the translated, unscaled centered crossing count over duration $T$. Differentiating the microscopic rank map at $\theta=0$, replacing its divergent primitive by a ramp of length $KT$ whose missing edge contributes $O(1/\sqrt{K})$ after dividing by $\sqrt{T}$, transporting the ramp by Euler-scale packets, and taking $K\to\infty$ last yields
\begin{equation}
\begin{gathered}
\lim_{T\to\infty}\frac{\|R_T\|_0^2}{T} = p B_*, \qquad\\
\lim_{T\to\infty}\frac{\|R_T - [X_x^{\rm S}C_x(T)]/p\|_0^2}{T} = 0.
\end{gathered}
\label{eq:curr-S}
\end{equation}
At flat $p=1/2$ in Hubbard, the two-sided rate is $pB_*=2/\pi$. An independent variance estimate holds in Class~M (Part~M, Sec.~D6, Eq.~(18)): with $j^X$ the spin-$1/2$ transverse current (zero conserved ballistic projection), subtracting the initial transverse density multiplied by the signed longitudinal crossing field leaves zero asymptotic variance rate in the successive large-time and profile-refinement limits, while the full two-sided rate is $\chi B$ (and $4\chi B$ for the laboratory electron current $2j^X$). A counting rms error of $o(\sqrt{T})$ over duration $T$ is negligible at this variance-rate scale.

This measures the residual on the same state and for the same physical current, in the setting of projection and noise questions raised in Refs.~\cite{Doyon2019,Doyon2025}. The phase is quadratic in wave number, so it drops out at first derivative order.

In the tracial carrier gas, even allowing arbitrary real weights from the distant counts, a linear combination of initial $X^{\rm S}$ components misses power $p\int |\widehat g(Q)|^2\sin^2(A_*\tau Q^2)\dd Q/(2\pi)$ (Part~S, D11). At a quarter turn this is nearly all the power of a narrow band. In Class~M a separate positive-state pair detects the missing quadrature (Part~M, D11).

On ballistic (Euler) time scales $t\sim L$, by contrast, both the signed shift ($O(L^{-1/2})$ relative to $L$) and the quadratic rotation ($O(L^{-1})$) vanish: free streaming of $m(k)$ in Class~S (Part~S, Sec.~D8) or the longitudinal Euler projection in Class~M together with the conserved transverse orientation reproduce the linear Euler mean (Part~M, Sec.~D11, Eq.~(35)), though occupations alone still omit a local rotation about an orthogonal axis.

\section{Sign, tag and timing tests}\label{sec:predictions}

Figure~\ref{fig:phase} displays the analytic Jordan response predictions~\eqref{eq:C-unified} in both reference classes, highlighting the coherent quadrature rotation and the distinction between closed-form free-carrier damping in Class~S and interacting longitudinal damping in Class~M. Five quantitative tests separate the microscopic mechanism from scalar closures and independent stochastic trajectories.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{phase.pdf}
\caption{Normalized Jordan responses, with the initial axis listed first. (a) Flat saturated Hubbard gas, $p=1/2$, $U=8$, $Q=1$. At $\tau=\pi$ the in-phase response vanishes and $C_{YX}=\ee^{-2}$. (b) Full-rank products, $m=1/4$, $J_{\rm H}=t_0=1$, $U=4$, $k=1$. Removing each model's attenuation reveals opposite signs for spin and electron number. The curves are analytic broad-envelope limits.}
\label{fig:phase}
\end{figure}

\subsection{Phase-Only Charge Pulses and Opposite-Contact Signs}\label{sec:pred-phase}

In Class~S, consider the concrete zero-drift integrated laboratory current observable (Part~S, Sec.~D2; continuity identity $\sum_x[g((x+1)/L)-g(x/L)]j_x=\sum_x g(x/L)\dot X_x^{\rm S}$):
\begin{equation}
\mathcal{I}_\tau(g) = \frac{1}{\sqrt{pL}}\sum_x\!\left[g\!\left(\frac{x+1}{L}\right)-g\!\left(\frac{x}{L}\right)\right]\int_0^{L^2\tau} j_x^{\rm lab}(t)\,\dd t.
\label{eq:curr-obs}
\end{equation}
Prepare two opposite imaginary superpositions between the aligned carrier gas and a normalized transverse flip packet $h$. Both states have identical initial occupation distributions, identical distributions of rotation-invariant charges, and zero initial charge wave $X^{\rm S}$, yet for $g=h$ the limiting means of their integrated currents~\eqref{eq:curr-obs} are opposite and nonzero on an open interval of positive clocks:
\begin{equation}
\langle\mathcal{I}_\tau(h)\rangle_{\pm} =
\mp\int\frac{\dd Q}{2\pi}\,|\widehat{h}(Q)|^2\,\ee^{-B_*\tau Q^2/2}\sin(A_*\tau Q^2).
\label{eq:phase-pulse}
\end{equation}
At flat $p=1/2$, $U=8$, and $Q$ concentrated near $1$, $B_*=4/\pi$ and $A_*=1/2$ give $\mp\ee^{-2}$ at $\tau=\pi$ where the same-quadrature line vanishes, and $-\ee^{-4}$ for the same-quadrature line at $\tau=2\pi$ [Fig.~\ref{fig:phase}(a)]. On a drifting Hubbard band $m(k)=p(1+\ell\sin k)$ ($0<m(k)<1$), the wave center moves at velocity $V=\ell$ with $A_{*,{\rm H}}=(2-\ell^2)/(pU)$, tested along $a=\operatorname{round}(\ell\tau L^2)$.

Preparing both the Hubbard chain and the supersymmetric $t$-$J$ chain with the same even carrier band $m(k)$ supported away from $k=0$ yields identical real damping $B_*$ (at $V=0$), whereas the rotation coefficients have opposite signs:
\begin{equation}
A_{*,{\rm H}} = \frac{\langle v^2 m\rangle_k}{Up^2} > 0, \qquad
A_{*,{\rm J}} = -\frac{\langle(1+\cos k)m\rangle_k}{p^2} < 0.
\label{eq:H-vs-tJ}
\end{equation}
Small-clock phase-to-density conversion therefore reverses sign between the two contacts.

\subsection{Quadrature Reversal in Full-Rank Polarized Fluids}\label{sec:pred-quad}

In Class~M, take $m=1/4$, $J_{\rm H}=t_0=1$, $U=4$, and narrow-band cosine and sine packets of unit $L^2$ norm at $k=1$ (envelope broadened last). Then $A=+1$ for XXX, $A=+1$ for Hubbard spin, and $A=-1$ for Hubbard $\eta$-charge (Table~\ref{tab:dictionary}; Part~M, Sec.~D7, Eq.~(19)). At $\tau=\pi/4$, the ratio $C_{YX}/C_{XX}$ is $-1$ for XXX, $-1$ for Hubbard spin, and $+1$ for Hubbard laboratory electron charge [Fig.~\ref{fig:phase}(b)]. At $\tau=\pi/2$, $C_{XX}=0$ while $|C_{YX}|=\ee^{-B\pi/4}$. By Cauchy-Schwarz in Eq.~\eqref{eq:b-B-M},
\begin{equation}
B \le \frac{\|Q\|_0\|\mathsf{V}Q\|_0}{m^2} \le \frac{\|Q\|_0\|[j^z]\|_0}{m^2} = \frac{3}{\sqrt{2}}
\label{eq:B-bound}
\end{equation}
for all three models at $m=1/4$, $J_{\rm H}=t_0=1$ (using $\Var(Z)=3/16,\ \Var(j^z)=3/32$ in XXX and $\Var(Z)=3/32,\ \Var(j^z)=3/16$ in Hubbard). Consequently $|C_{YX}(\pi/2)|\ge \ee^{-3\pi/(4\sqrt{2})} > 0.18$. Furthermore, within the operator band $(1-a)\rho\le\Gamma\le(1+a)\rho$ at $a=1/2$ and total relative entropy cap $0.5$ nat, there exist two positive preparations with identical initial occupation snapshots and neutral data whose $X$-wave expectations differ by a half-gap exceeding $0.013$ (Part~M, Sec.~D11), separating competing instruments at tolerance $0.01$ without computing $B$.

\subsection{Third-Charge Same-Entrance Tag Test}\label{sec:pred-tag}

To test whether the diffusive shift $D_\tau$ originates from the actual initial longitudinal fluctuations rather than an independent noise source of matching variance, tag a cosine $X$-entrance in Class~M with an initial conserved neutral odd charge $H_L$ (centered sum of local density $h_{3,i}$ divided by $L$ over $|x|<R_0 T$, $R_0>v_*\tau_*$, omitting the central buffer) and read the sine $X$-output (Part~M, Sec.~D7, Eqs.~(20)--(21)). By Eq.~\eqref{eq:b-B-M}, $\Cov(H,D_\tau)=\tau d_3$ with $d_3=(H,\mathsf{V}Q)_0/m=(H,[j^z])_0/m$, yielding
\begin{equation}
\frac{\omega\big(H_L\circ(X_L(c)\circ\alpha_{\tau T}X_L(s))\big)}
{\omega\big(X_L(c)\circ\alpha_{\tau T}X_L(c)\big)}
\longrightarrow k\tau d_3
\label{eq:tag-ratio}
\end{equation}
whenever the denominator has nonzero limit, because both heat and rotation factors cancel in the Gaussian identity for $\E[H\sin(kD_\tau)]$.

For XXX, choose positive scalar chirality $h_{3,i}=J_{\rm H}^2 s_{i-1}\cdot(s_i\times s_{i+1})$ (opposite sign to Eq.~(10) of Ref.~\cite{Zotos1996}), which contracts with $j^z$ on adjacent bonds to give $d_3=J_{\rm H}^3(\frac{1}{4}-m^2)$. For Hubbard in the spin frame (effective coupling $u=U$ for spin and $u=-U$ for $\eta$, inverting the site map on the tag in the laboratory $\eta$ test), write $j_{i,\sigma}$ for each species number current and use the conserved third charge~\cite{Zotos1996} (text following Eq.~(17), with interaction coefficient $u$ rather than $u/2$ of the energy current):
\begin{equation}
\begin{aligned} h_{3,i} = \sum_\sigma\!\big[ &(\ii t_0^2 c_{i+1,\sigma}^\dagger c_{i-1,\sigma}+\text{H.c.})\\
 &- u(j_{i-1,\sigma}+j_{i,\sigma})(n_{i,\bar\sigma}-\tfrac{1}{2})\big],\end{aligned}
\label{eq:h3-hub}
\end{equation}
giving $d_3 = 4u t_0^2(\frac{1}{4}-m^2)$. Notice that Eq.~\eqref{eq:b-B-M} also furnishes the strict lower bound $0 < d_3^2/(v_*\|H\|_0^2)\le B$. At $m=1/4$, $J_{\rm H}=t_0=1$, $U=4$, $k=1$, and $\tau=\pi/4$, Eq.~\eqref{eq:tag-ratio} predicts $3\pi/64$ (XXX), $3\pi/4$ (Hubbard spin), and $-3\pi/4$ (Hubbard charge). Any independently sampled displacement with the correct marginal width gives zero.

\subsection{Two-Clock Correlations and Signed Return in Smooth Releases}\label{sec:pred-twoclock}

\emph{Two-arm two-clock test (Part~M, Sec.~D7, Eq.~(22)).}---Prepare two separated packet arms in the same $O(L)$ region (separation large in envelope widths) with complex unit-norm profiles $u_1,u_2$ near $+k$. Form the ordered product of $P_L(u_1)^\dagger\alpha_{sT}P_L(u_1)/(\omega(np)\ee^{\ii As k^2})$ with the adjoint of the corresponding factor at clock $2s$. Because both arms share the same crossing trajectory $D$, the limit is
\begin{equation}
\E\big[\ee^{\ii k(D_s-D_{2s})}\big] = \ee^{-B k^2 s/2},
\label{eq:two-clock}
\end{equation}
whereas independent marginal shifts at $s$ and $2s$ give $\ee^{-3Bk^2 s/2}$. An $X$-only variant normalizes each symmetrized pair by $\chi\cos(At_j k^2)$ where nonzero. An independently generated Brownian trajectory passes Eq.~\eqref{eq:two-clock} but fails the third-charge tag~\eqref{eq:tag-ratio}.

\emph{Signed return in a smooth release (Part~S, Sec.~D8, Eqs.~(26)--(28)).}---Prepare a Class~S Hubbard product carrier gas with linear density gradient $p(u)=p+\lambda u$ ($u=x/L^2$) on the light cone. Conserving the mean rank across the moving center $L^2 a(\tau)$ fixes $a(\tau)$ through
\begin{equation}
p\,a(\tau) + \tfrac{1}{2}\lambda\big(a(\tau)^2 + 2\tau^2\big) = 0.
\label{eq:moving-rank}
\end{equation}
Replacing $V\tau$ by $a(\tau)$ in the crossing indicator, using the initial-to-final density ratio for the packet coordinate and integrating the contact curvature along the swept region (Part~S, D8) yields the inhomogeneous wave law. For small $\lambda\neq 0$, the curved trajectory $a(\tau)\approx -(\lambda/p)\tau^2$ causes carrier velocities lying between two successive mean slopes to sweep an initial spatial interval twice in opposite directions. Adjacent increments of the rank count divided by $L$ therefore have \emph{strictly negative covariance}, even though both marginal variances grow. Matching the measured marginal variances with independent increments underestimates the damping of a two-clock cross line.

\subsection{Few-Ray Counterexample to Pair-Coherence Closures}\label{sec:pred-fewray}

As an independent non-diagonal test outside the macroscopic gas, Part~S, Sec.~D9 examines few separated incident doublon and vacancy rays in the Hubbard chain (building on two-particle resonant pairing~\cite{ZhangSong2015}). Equal scalar occupation channels can produce opposite unit ordinary cut transfer unless imaginary exchange is measured, and in a three-ray train even complete two-window reduced density matrices leave a $\pm 1/4$ ambiguity in ordinary bond transfer after two collisions, demonstrating that pair coherences alone do not close the dynamics.

\section{Information Complexity: Sliding Windows vs. Collective Means}\label{sec:info}

We now quantify how much initial information must be measured to predict the propagated wave across a family of admissible preparations.

\subsection{Exact Identifiability}\label{sec:identifiability}

For the saturated phase-only preparations of Part~S, D6, let $s$ be the imaginary tilt and $h$ the nonzero, real, compactly supported incoming shape. All translated charge readings at a fixed positive clock determine the signed measure $\mathbb{E}[-\ii s\,\ind_{D_\tau\in\cdot}]$ if $A_*\ne0$: its Fourier transform is multiplied by $\widehat h(-Q)\sin(A_*\tau Q^2)$, whose zeros are isolated. In Class~M, measuring both output quadratures for all translates determines the complex first moment pushed to $x/L+D_\tau$ on the resolved band. For the fixed central marks of Part~M, D8.2, one can also identify a signed scalar law from $X$ alone when the Fourier overlap times the relevant sine or cosine is nonzero on an open interval. The law is Gaussian dominated, so its Fourier transform is entire.

\begin{table*}[t]
\caption{Prediction costs at absolute error $\varepsilon$. Windows supply complete joint states with $w_L\to\infty$ and $w_L=o(L)$ in S, $w_L=o(L^2)$ in M. The S rows refer to the phase-only current at $\varepsilon=0.155$; the M rows refer to the specified sine packet at small error. Collective counts in M cover the whole clock interval, while the window test is at one clock.}
\label{tab:info}
\begin{ruledtabular}
\begin{tabular}{llll}
Probe & Preparation constraint & Exact-window order & Sufficient collective data \\
\hline
S: Hubbard current & Fixed gas, tilt at most $0.4$ & $5$ & $O(\varepsilon^{-1}\sqrt{\log(1/\varepsilon)})$ bins per clock \\
S: same current & Entropy budget $0.5$ nat & No fixed order & $O(\varepsilon^{-3/2})$ bins per clock \\
M: sine packet & Two-sided operator band & $\sim 2\log(1/\varepsilon)/\log\log(1/\varepsilon)$ & $\Theta(\varepsilon^{-2})$ means \\
M: same packet & Positive total entropy cap & No fixed order & $\Theta(\varepsilon^{-2})$ means
\end{tabular}

\end{ruledtabular}
\end{table*}

\subsection{Sliding-Window Obstructions and Sharp Thresholds}\label{sec:windows}

Suppose an experimentalist accesses the \emph{exact} joint reduced density matrices of all $k$-tuples of sliding spatial windows of length $w_L\to\infty$ ($w_L=o(L)$ in Class~S; $w_L=o(L^2)$ in Class~M).

\emph{Saturated carrier (Part~S, Secs.~D6, D10).}---In the two-branch family with a purely imaginary coherence, consider the current observable~\eqref{eq:curr-obs} at $p=1/2$, $U=8$, $\tau=\pi$ for the fixed odd sine train of Part~S, Sec.~D10, under a $0.5$ nat relative-entropy budget measured against the unmarked two-branch reference (fixed central packet and saturated carrier gas, not an unpolarized four-state Gibbs state), with target absolute error $0.155$. The minimax error for $k$ windows is given explicitly before the experiment by Part~S, Sec.~D6, Eq.~(22):
\begin{itemize}
\item \emph{Bounded tilt:} Fixing the carrier law and restricting the imaginary tilt modulus to at most $0.4$ reduces the problem to Gaussian $L^1$ approximation by polynomials of degree at most $k-1$. Four windows leave worst-case radius $>0.159$, whereas five achieve $<0.151$, fixing the exact least order at $k=5$.
\item \emph{Entropy alone:} Allowing both the remote carrier law and imaginary tilt to vary subject only to their total classical-quantum relative entropy $\le 0.5$ nat invokes the exponential-integrability dual, in which only degrees $\le 2$ survive; the minimax radius exceeds $0.318$ at every fixed order $k$ (least order $\infty$).
\end{itemize}

\emph{Mixed polarization (Part~M, Sec.~D10).}---For the sine packet of Part~M, Eq.~(26), at a positive clock where $\cos(A\tau k^2)$ has one strict sign across its band, compare the two-sided operator band $(1-a)\rho\le\Gamma\le(1+a)\rho$ ($0<a<1$) against the total relative-entropy class $D(\Gamma\|\rho)\le C$ ($C>0$, comparable at $\log(1+a)\le C$). In the operator band, the least window order scales asymptotically as $2\log(1/\varepsilon)/\log\log(1/\varepsilon)$, set by the Hermite degree of the crossing phase. Under the total entropy constraint alone, a vanishing probability weight placed far in the tail cancels every extra fixed high moment while retaining a finite response, leaving a strictly positive error floor at every fixed $k$.

Both lower bounds apply to \emph{complete joint reduced density matrices}---including arbitrary entangled measurements across the $k$ windows---not merely to low-order charge moments. This is proved by grouping modes into separated batches (Part~S, Sec.~D6) or extracting a visible binary histogram of a conserved neutral tag (Part~M, Sec.~D10) and repairing finitely many ordinary or factorial moments exactly so that opposite admissible preparations share identical $k$-window marginal states. If, moreover, each window matrix carries a fixed positive trace-norm error as $L\to\infty$, every fixed order $k$ fails even in the bounded classes because a small window sees vanishing weight of the central packet in S or a vanishing share of the exterior tag in M (Part~S, Sec.~D7; Part~M, Sec.~D10).

\subsection{Collective Means, Channel Counts, and Sampling}\label{sec:collective}

Measuring collective crossing observables over the ballistic horizon of length $O(L^2)$ gives an alternative:

\emph{Sharp channel scaling in Class~M (Part~M, Secs.~D9, D11).}---For a bounded clock interval of nonzero length and a menu with common compact frequency support, uniformly bounded spectral derivatives through order five, and the sine test of Part~M, Sec.~D9, Eq.~(26) on a positive-length subinterval with a fixed strict cosine sign across its band, predicting the $X$-wave uniformly to absolute error $\varepsilon$ requires and is achieved by $\Theta(\varepsilon^{-2})$ single-copy real collective means in \emph{both} the operator-band and total-entropy classes. The $\Omega(\varepsilon^{-2})$ lower bound holds even with exact noiseless reporting and arbitrary nonlinear decoding: on a strip of positive probability, the rescaled clock increments of the predicted reading have a bounded joint density, so no low-dimensional channel set can cover a fixed fraction of them; positive effects on the generally noncommuting exterior operators lift this obstruction to exact equalities at finite $L$. A matching multiresolution clock-grid list of $O(\varepsilon^{-2})$ collective expectations (chosen before selecting the future profile) attains the upper bound.

\emph{Discretization and sample complexity (Part~S, Sec.~D7; Part~M, Sec.~D8).}---At fixed profile bandwidth, rounding the crossing count to $O(\varepsilon pL)$ in Class~S (or $O(|m|L\varepsilon)$ in Class~M) suffices. In Class~S, a clock grid of spacing $O(\varepsilon^2)$ in $\tau$ and displacement bins of width $O(\varepsilon)$ in $D$ uses $n=O(\varepsilon^{-1}\sqrt{\log(1/\varepsilon)})$ bins per clock under bounded tilt and $n=O(\varepsilon^{-3/2})$ under the entropy budget (the budget justifies tail truncation). For deterministic reporting, an error of $O(\varepsilon/n)$ per bin suffices. To achieve $O(\varepsilon)$ total sampling error per clock jointly across $m_{\rm c}$ clocks, it suffices to use two independent settings with $O((n+\log(m_{\rm c}/\alpha))/(p\varepsilon^2))$ copies per setting at failure probability $\alpha$. In Class~M, for $n$ clipped collective scores bounded in magnitude by $N$ and per-score tolerance $\delta$, Hoeffding concentration gives $\lceil 2N^2\delta^{-2}\log(2n/\alpha)\rceil$ copies per setting at failure probability $\alpha$. Implementing the neutral collective readout $D_{L,\tau}$ may require diagonalizing overlapping local sums, whose gate complexity is not priced as single-site readout; number-invariant Hubbard protocols additionally employ an external aligned reference region or local pair-phase differences (Part~S, Sec.~D7; Part~M, Sec.~D11).

\section{Regimes of validity}\label{sec:scope}

The two microscopic arguments have different requirements.

\begin{enumerate}
\item \emph{Saturated support and band gap (Class~S):} Theorem~\ref{thm:S} relies on zero reversed-carrier density so that the contact intertwiner acts on a free background, and on a momentum gap around $k=0$ in $t$-$J$ to control the rapidity pole. At finite reversed-spin density, fixed-row contact determinants cease to yield uniform norm bounds.
\item \emph{Finite polarization and product structure (Class~M):} Theorem~\ref{thm:M} requires the open-chain exchange identity~\eqref{eq:open-yangian} and an infinite-temperature biased product state~\eqref{eq:rho-mixed} with $m\neq 0$. As $m\to 0$, height localization and division by $m$ break down and anomalous scaling can intervene~\cite{Fava2020}. Extending the torque bound to finite-temperature Gibbs states would require replacing the exact product-word orthogonality used in the diameter-shell estimate~\eqref{eq:shell-bound}.
\item \emph{Static filter:} The finite matrices $\mathsf V_R$ converge strongly. The construction gives an upper bound $B_{\rm cap}$ for choosing a clock mesh; the length needed for a specified projector accuracy is unknown.
\end{enumerate}

An open question is how to control the torque and the full packet in correlated finite-temperature states where the centered-word decomposition loses its exact orthogonality.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820328/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820328}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}